\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage[a4paper,textwidth=160mm,top=22mm,bottom=23mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs,graphicx,enumitem,array,tabularx}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,fit,shapes.geometric}
\usepackage{caption,titlesec,fancyhdr,fancyvrb}
\usepackage{xurl,hyperref,bookmark}
\definecolor{Ink}{HTML}{142C40}
\definecolor{Blue}{HTML}{14558D}
\definecolor{Rust}{HTML}{AD4318}
\definecolor{Teal}{HTML}{007268}
\definecolor{Plum}{HTML}{79467E}
\definecolor{Pale}{HTML}{E9EFF4}
\definecolor{Slate}{HTML}{475E72}
\hypersetup{colorlinks=true,linkcolor=Blue,urlcolor=Blue,citecolor=Teal,
 pdfauthor={Ivan Litvak},pdftitle={The diameter of the two-column Globe puzzle},
 pdfsubject={A proof of the CayleyPy conjecture and a count of farthest positions}}
\color{Ink}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{Ink}}{\textcolor{Teal}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{Ink}}{\textcolor{Teal}{\thesubsection}}{.6em}{}
\titlespacing*{\section}{0pt}{1.8ex plus .3ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.5ex plus .3ex minus .2ex}{.6ex}
\newtheoremstyle{result}{7pt}{6pt}{\normalfont}{}{\sffamily\bfseries\color{Blue}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\setlist{leftmargin=1.6em,topsep=3pt,itemsep=2pt,parsep=1.5pt}
\newenvironment{plate}{\par\smallskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\smallskip}
\newcommand{\key}[1]{{\sffamily\bfseries\color{Teal}#1}}
\newcommand{\lead}[1]{\par\smallskip{\sffamily\bfseries\color{Blue}#1}\enspace\ignorespaces}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\gl}[1]{\mathrm{Globe}(#1,1)}
\newcommand{\cm}[1]{\textcolor{Teal}{#1}}
\newcommand{\cp}[1]{\textcolor{Blue}{#1}}
\renewcommand{\arraystretch}{1.13}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\tikzset{every picture/.style={font=\sffamily\small,>=Latex,line cap=round,line join=round},
 guide/.style={draw=Slate!50,thin},flow/.style={->,draw=Teal,line width=1.1pt},
 arrow/.style={->,draw=Blue,line width=1.05pt},
 note/.style={text=Slate,font=\sffamily\footnotesize},
 labelhead/.style={font=\sffamily\bfseries\footnotesize,text=Slate},
 box/.style={draw=Blue!55,fill=Blue!4,rounded corners=2pt,align=center,inner sep=5pt}}
\begin{document}
\thispagestyle{opening}
{\raggedright\sffamily\bfseries\fontsize{21}{24}\selectfont
The diameter of the two-column Globe puzzle\par}
{\large Ivan Litvak}\quad{\sffamily\small\color{Slate}Independent researcher}\par
\textcolor{Teal}{\rule{\linewidth}{1.1pt}}\par
\key{Abstract.}
A turn exchanges the two labels in one row of a Globe puzzle.
A flip reverses an entire column. We prove the CayleyPy conjecture that,
with $n+1$ rows and distinct labels, the diameter is
$\lceil(5n+12)/4\rceil$ for every $n\ge3$. Fixing the sequence of flips
makes the row pairs independent. Only seven different tables of turn costs
arise, and four of them apply to every position. Averaging these four costs
gives the upper bound. Two local arrangements force equality and lead to
an exact count of the farthest positions. The accompanying Lean proof
checks the distance formula and its sharp maximum in the paired model.

\section{What does a flip cost?}
Consider the two-column case $\gl n$ of the Globe puzzle in
CayleyPy~\cite{code}. Start with distinct labels. In one move we may
exchange the entries of any one row, reverse the left column ($L$), or
reverse the right column ($R$). Every move is its own inverse. We measure
distances in the connected component of the initial board.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\lab/\vals in {
  0/{Initial board}/{0,1,2,3,4,5,6,7},
  4.8/{Turn the top row}/{1,0,2,3,4,5,6,7},
  9.6/{Flip the right column}/{0,7,2,5,4,3,6,1}}{
  \begin{scope}[shift={(\dx,0)}]
  \node[labelhead] at (.4,.70) {\lab};
  \foreach \v [count=\i from 0] in \vals{
    \pgfmathtruncatemacro{\j}{mod(\i,2)}
    \pgfmathtruncatemacro{\r}{floor(\i/2)}
    \pgfmathtruncatemacro{\outerpair}{(\r==0)||(\r==3)}
    \ifnum\outerpair=1\def\shadepair{Teal}\else\def\shadepair{Blue}\fi
    \node[draw=\shadepair!55,fill=\shadepair!7,minimum width=6.5mm,minimum height=5.1mm,
          rounded corners=.6pt,font=\ttfamily\small,text=\shadepair!85!black]
       at (.8*\j,-.59*\r){\v};
  }
  \ifdim\dx pt=0pt
    \foreach \r/\name in {0/$a$,1/$b$,2/$b$,3/$a$}
      \node[note] at (-.63,-.59*\r) {\name};
  \fi
  \ifdim\dx pt=4.8pt
    \draw[<->,Rust,thick,>=Stealth] (-.15,.34)--(.95,.34);
  \fi
  \ifdim\dx pt=9.6pt
    \draw[<->,Rust,thick,>=Stealth] (1.19,0) to[out=0,in=0,looseness=1.15] (1.19,-1.77);
    \draw[<->,Rust,thick,>=Stealth] (1.19,-.59) to[out=0,in=0,looseness=1.14] (1.19,-1.18);
  \fi
  \end{scope}}
\end{tikzpicture}
\captionof{figure}{Each of the two boards on the right is one move from the initial board.
The turn changes only pair $a$. The flip exchanges two labels in each of $a$ and $b$ at the same time.}
\label{fig:board}
\end{plate}

\begin{theorem}[CayleyPy diameter conjecture]\label{thm:diam}
Write $n+1=2m+s$ with $s\in\{0,1\}$. For every $n\ge3$,
\[
 \operatorname{diam}\gl n
 =\left\lfloor\frac{5m+5}{2}\right\rfloor+s
 =\left\lceil\frac{5n+12}{4}\right\rceil .
\]
The diameters for $n=1,2$ are $4,5$, respectively.
\end{theorem}
The conjecture appears in the row \emph{Globes $n/1$} of Table~4
in Chervov et al.~\cite{cay}. Relabelling every tile commutes with each move.
We can therefore send any chosen starting board in the component to the
initial board by a graph automorphism. It suffices to maximize distance from that board.

\lead{Mirror pairs.}
Pair the top row with the bottom row and continue inwards, as in
Figure~\ref{fig:board}. Number the positions in each pair locally by
$\left(\begin{smallmatrix}0&1\\2&3\end{smallmatrix}\right)$ and write
the labels in row order, starting at \texttt{0123}. The turns are
$u=(01)$ and $v=(23)$. The flips restrict to $(02)$ and $(13)$.
As in the mirror-pair description of Scherphuis~\cite{scher}, the
conjugate $LuL=(21)$ acts on just this pair. Together with $u,v$ it
generates $S_4$. Hence all $24^m2^s$ positions are reachable.
The lone middle row, if present, adds one to the maximum distance.
It remains to account for the flips shared by the $m$ pairs.

\lead{The obstruction to adding local distances.}
In Figure~\ref{fig:board} each pair on the right is one flip from its
initial state. Adding those distances gives two, although one flip
solves both pairs. To retain the saving one must remember \emph{which}
flips each pair uses, and in which order.
\clearpage
\section{From infinitely many flip sequences to seven profiles}
Delete every turn from a solution path, leaving a word $w$ in $L,R$.
Read paths from the initial board to a target. For a local arrangement $y$,
let $p_w(y)$ be the fewest turns needed to reach $y$ in one pair with
exactly these flips, or $\infty$ if this is impossible. Call the function
$p_w$ the \emph{profile} of $w$. For a tuple of pairs $x=(x_1,\ldots,x_m)$
the distance, ignoring the middle row, is
\begin{equation}\label{eq:fixed}
 d(x)=\min_w\left(|w|+\sum_{i=1}^m p_w(x_i)\right).
\end{equation}
Indeed, projecting any path gives the lower bound for its word. Conversely,
choose an optimal local path for each pair with the same feasible word.
In each gap between flips, including the two end gaps, concatenate the turns
of all pairs in any fixed order. Each turn acts on its own pair. Perform
the next common flip once. This realizes the indicated cost.

\lead{Compute one column at a time.}
Inside a gap the two turns commute and square to the identity. The four
possibilities $I,u,v,uv$ cost $0,1,1,2$ turns, respectively. Applying them
to \texttt{0123} gives the finite entries of $p_\epsilon$. To append $g=L$
or $R$, undo the last gap and then undo the flip. Since all four gap
permutations and both flips are involutions, we obtain
\begin{equation}\label{eq:update}
 p_{wg}(y)=\min_{h\in\{I,u,v,uv\}}\bigl(p_w(g(h(y)))+|h|\bigr).
\end{equation}
For instance, $p_{RR}(\texttt{0123})=0$ since two right flips cancel.
Equation~\eqref{eq:update} gives the following finite certificate.
\begin{plate}
\small
\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}llrrr@{\hspace{6mm}}rrrr@{}}
\toprule
Local arrangements & Type & $\epsilon$ & $R$ & $L$ & $A$ & $B$ & $C$ & $D$\\
\midrule
\texttt{0321} & \cm{$X$} & $\infty$ & 0 & 4 & 3&3&0&4\\
\texttt{1230 3012} & \cm{$X$} & $\infty$ & 2 & 2 & 3&3&2&2\\
\texttt{2103} & \cm{$X$} & $\infty$ & 4 & 0 & 3&3&4&0\\
\texttt{0123} & \cp{$Y$} & 0 & $\infty$ & $\infty$ & 0&4&3&3\\
\texttt{1032} & \cp{$Y$} & 2 & $\infty$ & $\infty$ & 2&2&3&3\\
\texttt{3210} & \cp{$Y$} & $\infty$ & $\infty$ & $\infty$ & 2&2&3&3\\
\texttt{2301} & \cp{$Y$} & $\infty$ & $\infty$ & $\infty$ & 4&0&3&3\\
\midrule
\texttt{0132 1023} & & 1 & $\infty$ & $\infty$ & 1&3&2&2\\
\texttt{0213 3120} & & $\infty$ & 2 & 2 & 1&3&2&2\\
\texttt{2310 3201} & & $\infty$ & $\infty$ & $\infty$ & 3&1&2&2\\
\texttt{0231 0312 1320 3021} & & $\infty$ & 1 & 3 & 2&2&1&3\\
\texttt{1203 2013 2130 3102} & & $\infty$ & 3 & 1 & 2&2&3&1\\
\texttt{1302 2031} & & $\infty$ & 2 & 2 & 3&1&2&2\\
\midrule
Shared length $\ell$ & & 0&1&1&2&2&3&3\\
\bottomrule
\end{tabular}
\captionof{table}{Minimum numbers of turns for one pair. The last row gives the shortest
flip length, paid once for the board. Here $A=RR$, $B=RL$, $C=RRR$, $D=RRL$
denote profiles of representative words.}
\label{tab:globe}
\end{plate}

\begin{plate}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Profile & $\epsilon$ & $R$ & $L$ & $A$ & $B$ & $C$ & $D$\\
\midrule
Append $R$ & $R$&$A$&$B$&$C$&$D$&$A$&$B$\\
Append $L$ & $L$&$B$&$A$&$D$&$C$&$B$&$A$\\
\bottomrule
\end{tabular}
\captionof{table}{Transitions obtained by applying~\eqref{eq:update} to each column of
Table~\ref{tab:globe}. For example, appending $L$ to $C$ gives $B$.}
\label{tab:trans}
\end{plate}

The second table proves closure by induction on word length.
The first visits from $\epsilon$ occur in successive groups
$\{\epsilon\}$, $\{R,L\}$, $\{A,B\}$, $\{C,D\}$.
Replacing a word by the shortest representative of its profile changes
no turn cost. Thus~\eqref{eq:fixed} has just seven candidate costs.
\clearpage
\section{A bound that a mixture attains}
\begin{proof}[Proof of Theorem~\ref{thm:diam}]
\textbf{Upper bound.}
The challenge is to keep all seven options expensive at once. Start with
the four columns $A,B,C,D$ that work for every tuple. Write
$T_P=\ell_P+\sum_i P(x_i)$ for $P$ among these four. In any row of
Table~\ref{tab:globe}, the last four entries sum to either 8 or 10.
The shared lengths contribute $2+2+3+3=10$ once in total. Thus
\[
 d(x)\le\min_P T_P\le
 \frac{T_A+T_B+T_C+T_D}{4}\le\frac{10m+10}{4}.
\]
Write $D_*=\lfloor(5m+5)/2\rfloor$ for the resulting integer bound.

\textbf{Why mix two arrangements?}
A position near the bound should spend 10 in each row and keep the four
totals nearly equal. The two balanced rows
\[
\begin{array}{c@{\quad}cccc@{\qquad}l}
   & A&B&C&D & \text{unavailable shorter profiles}\\
   \texttt{1230} & 3 & 3 & 2 & 2 & \epsilon\\
   \texttt{3210} & 2 & 2 & 3 & 3 & \epsilon,R,L
\end{array}
\]
trade one turn between the two pairs of columns. Take $k$ copies of
\texttt{1230} and $m-k$ of \texttt{3210}. When $0<k<m$ all three
shorter profiles are unavailable and
\[
 T_A=T_B=2+2m+k,\qquad T_C=T_D=3+3m-k .
\]
The two lines cross at $k=(m+1)/2$. For $m\ge2$, taking $k=\lceil m/2\rceil$
uses both arrangements. The totals differ by at most one and their
minimum is $D_*$. This gives a matching lower bound for every $m\ge2$.

\textbf{Middle row and small boards.}
No flip changes the middle row. If present, it takes exactly one extra
turn to reverse, independently of all pairs. For $s=0,1$ the substitution
$n=2m+s-1$ gives $D_*+s=\lceil(5n+12)/4\rceil$ by separating the two
parities of $m$. For $m=1$, taking the minimum including all seven lengths
in Table~\ref{tab:globe} gives layer sizes $(1,4,10,8,1)$.
The diameter is then $4+s$.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=1.84cm,y=1cm]
\foreach \k in {2,6}{
  \fill[Rust!8,rounded corners=2pt] (\k-0.41,.54) rectangle (\k+.41,-1.14);
  \node[font=\sffamily\bfseries\footnotesize,text=Rust] at (\k,.38) {shared};}
\foreach \yy/\p/\vals in {0/a/{0123,1023,1320,1302,1302,1302,1203,1230},
                         -.87/b/{0123,0123,0321,0321,3021,3012,3210,3210}}{
 \node[labelhead] at (-.57,\yy) {$\p$};
 \foreach \v [count=\i from 0] in \vals{
  \node[font=\ttfamily\small,inner sep=1.5pt] (\p\i) at (\i,\yy) {\v};
  \ifnum\i>0\relax
    \pgfmathtruncatemacro{\before}{\i-1}
    \draw[guide,->] (\p\before)--(\p\i);
  \fi}}
\foreach \i/\p/\turn in {1/a/u,3/a/v,4/b/u,5/b/v,7/a/v}{
 \pgfmathtruncatemacro{\before}{\i-1}
 \draw[flow] (\p\before)--node[above,inner sep=1pt,font=\footnotesize,text=Teal] {$\turn$}(\p\i);}
\foreach \i in {2,6}{
 \pgfmathtruncatemacro{\before}{\i-1}
 \foreach \p in {a,b}{\draw[->,Rust,thick] (\p\before)--(\p\i);}
 \node[font=\small,text=Rust] at (\i-.5,-.43) {$R$};}
\end{tikzpicture}
\captionof{figure}{A shortest path for $m=2$. Read from left to right, with labels
numbered locally. Pair $a$ uses $uRvRv$ and pair $b$ uses $RuvR$.
The two $R$ moves coincide, so five turns and two flips suffice.
The competing totals are $(7,7,8,8)$.}
\label{fig:trace}
\end{plate}

\lead{Why two different mixtures can be farthest.}
For $\gl{15}$ we have $m=8$. In the family above the two costs are
$18+k$ and $27-k$. Increasing $k$ helps until the second cost becomes
the smaller one. The crossing is at $4.5$, so either adjacent integer
attains 22.
\begin{plate}
\begin{tikzpicture}[x=1.18cm,y=.32cm]
\foreach \y in {19,20,21,22,23,24,25}{
  \draw[guide] (.82,\y)--(7.14,\y);
  \node[anchor=east,note] at (.76,\y) {\y};}
\foreach \k in {1,...,7}{
  \node[note] at (\k,17.95) {\k};
  \fill[Blue] (\k,18+\k) circle(1.6pt);
  \fill[Rust] (\k,27-\k) circle(1.6pt);}
\draw[Blue,thick] (1,19)--(7,25) node[right,Blue,font=\footnotesize] {$18+k$};
\draw[Rust,dashed,thick] (1,26)--(7,20) node[right,Rust,font=\footnotesize] {$27-k$};
\foreach \k in {4,5}{\draw[Teal,very thick] (\k,22) circle(4pt);}
\draw[Teal,thick] (4,22.55)--(4,23.5)--(5,23.5)--(5,22.55);
\node[note,text=Teal,anchor=south] at (4.5,23.55) {largest minimum};
\node[note,anchor=west] at (7.26,17.95) {$k$};
\end{tikzpicture}
\captionof{figure}{The smaller cost at each integer is the distance of that
mixture. The circled points give two classes of farthest positions.}
\end{plate}
\clearpage
\section{How many positions attain the diameter?}
For $m\ge2$ define
\[
 K_m=\{k\in\mathbb Z: 0<k<m,\ D_*-2-2m\le k\le 3+3m-D_*\}.
\]
\begin{corollary}
The number of positions at maximum distance from a fixed board is
\[
 \sum_{k\in K_m}
 \binom{m}{k}\binom{2k}{k}\binom{2(m-k)}{m-k}
\]
for $m\ge2$. For example, $m=8$ gives $K_8=\{4,5\}$ and
$343\,000+282\,240=625\,240$ farthest positions.
\end{corollary}
\begin{proof}
For equality, all four totals must reach $D_*$. The slack
$10m+10-4D_*$ is zero for odd $m$ and two for even $m$.
Every row outside the marked classes $X,Y$ loses two, so at most one can occur.
With one such row the totals must all be equal. Yet the row makes exactly one
of $A-B,C-D$ equal to $\pm2$, while on marked rows both differences
are multiples of four. The lengths cancel within each pair of columns.
Thus every row is marked.

With $k$ rows of class $X$, the two averages $(T_A+T_B)/2$ and
$(T_C+T_D)/2$ are $2+2m+k$ and $3+3m-k$. Both must reach $D_*$,
which gives the displayed bounds on $k$. Each exceeds $D_*$ by at most
one. Deviations from these averages are even, so $T_A=T_B$ and $T_C=T_D$.
The interval excludes $k=0$. It allows $k=m$ only at $m=2$, where
the one-flip columns save two moves over $C,D$ and give at most $5<7$.
For a mixed tuple an $X$ blocks $\epsilon$ and a $Y$ blocks $R,L$,
so the conditions suffice.

Choose the $k$ positions of class $X$. There $(C-D)/4$ takes values
$-1,0,1$ with multiplicities $1,2,1$, and $A=B$. The balanced choices
number $[z^0](z^{-1}+2+z)^k=\binom{2k}{k}$. Class $Y$ gives the other
central binomial coefficient with the roles reversed. The middle row must
be reversed when present, giving exactly one choice.
\end{proof}

\lead{Formal scope.}
In the supplied Lean 4 project, \code{Globe.exact\_distance} proves
attainment and minimality for paths of individual turns and common flips.
\code{Globe.globe\_diameter} proves the maximum from the solved position
for every $n\ge1$, including the middle row. The translation from the
physical board to the listed 24 arrangements, transitivity by relabelling
and the count above are justified in the text.

{\small\color{Slate}\textsf{\bfseries Origin and disclosure.}
This note develops the Globe argument from the author's MultiGPUBFS
study~\cite{bfs}. It supplies the separate proof and connects the cost
recurrence to paths in Lean. Ivan Litvak directed the study and supplied
resources. Codex developed the proof, formalization, text and diagrams.
No human verification of the mathematical proof is claimed.\par}

\end{document}